\documentclass[11pt]{article}
\usepackage[a4paper,margin=29mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,microtype,tikz,array}
\usepackage[hidelinks,pdfencoding=auto]{hyperref}
\usepackage{bookmark}
\ifdefined\pdfinfoomitdate \pdfinfoomitdate=1 \pdftrailerid{} \fi
\hypersetup{pdfauthor={Obinna Okechukwu},pdftitle={Christol's hypergeometric series: infinite Hadamard grade and an explicit rational diagonal},pdfsubject={Hadamard factorization of power series},pdfkeywords={Hadamard grade, rational diagonals, algebraic power series}}
\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\step}[1]{\par\smallskip\noindent\textbf{#1}\enspace\ignorespaces}
\newcommand{\C}{\mathbb C}\newcommand{\Q}{\mathbb Q}\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T}
\newcommand{\hg}{\operatorname{hg}}\newcommand{\dg}{\operatorname{dg}}

\newcommand{\lcm}{\operatorname{lcm}}\newcommand{\diag}{\operatorname{Diag}}

\title{Christol's hypergeometric series: infinite Hadamard grade and an explicit rational diagonal}
\author{Obinna Okechukwu}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Christol asked whether the hypergeometric series $H={}_3F_2(1/9,4/9,5/9;1/3,1;z)$ could be obtained by multiplying the coefficients of two algebraic series of height one. The same series became a test case for his conjecture on rational diagonals. Abdelaziz, Koutschan and Maillard gave evidence for a diagonal representation. Jordan's preprint establishes existence for both $H$ and $S={}_3F_2(1/7,2/7,4/7;1/2,1;z)$.

We prove that neither series is a coefficientwise product of finitely many algebraic series, even over the complex numbers. For $S$ this proves a conjecture of Yurkevich and removes the Rohrlich--Lang hypothesis from a result of Rivoal and Roques. A two-colouring argument on the rational circle rules out factorizations even when parameters cancel between factors and the coefficients must first be restricted to arithmetic progressions of unknown step.

For $S$ we give an explicit rational function over the rationals in three variables whose diagonal is $S$. A contour enclosing two colliding branch points selects the algebraic branch used in the formula. Three variables are necessary.
\end{abstract}


\section{Introduction}
Write $(a)_n=\prod_{j=0}^{n-1}(a+j)$. Consider the two series
\[
\begin{aligned}
 H(z)&=\sum_{n\ge0}\frac{(1/9)_n(4/9)_n(5/9)_n}{(1/3)_n(n!)^2}z^n,\\
 S(z)&=\sum_{n\ge0}\frac{(1/7)_n(2/7)_n(4/7)_n}{(1/2)_n(n!)^2}z^n.
\end{aligned}
\]
There are two ways to explain the arithmetic of such a series by means of simpler functions. One can multiply the coefficients of several algebraic functions, matching equal indices. Alternatively, one can take the coefficients of a single rational function on a diagonal. The first construction ties the variables to separate factors. The second allows them to interact.

Christol \cite[\S VII]{christol} asked whether two height-one factors suffice for $H$. The implicit factorial in hypergeometric notation matters. Each denominator in the displayed formulas contains two copies of $(1)_n$, and it is this multiplicity that will force exactly two nonempty rows. Rivoal and Roques \cite[Proposition 1 and \S10]{rr} explained the algebraic formulation of the question and obtained a proof of infinite grade for $S$ under the Rohrlich--Lang conjecture. Yurkevich \cite[Conjecture 10.6, p.~167]{yur} conjectured that $S$ has infinite Hadamard grade. In the terminology of Allouche and Mend\`es France \cite{amf}, $\hg(f)$ is the least positive number of series algebraic over $\C(z)$ whose coefficientwise product is $f$, with value $\infty$ if there is no such expression.

The diagonal question has a different history. Christol's conjecture \cite{glob} predicts a rational diagonal representation for a globally bounded D-finite series over $\Q$. Here global boundedness means positive radius of convergence and integral coefficients after rescaling the variable and multiplying by a constant. Bostan, Boukraa, Christol, Hassani and Maillard \cite{ising} studied this question through multiple integrals and examples including the ninths. Abdelaziz, Koutschan and Maillard \cite{akm} gave two arguments in favour of diagonality for $H(27z)$. The rescaling does not affect the question, since it can be made in a single variable of a rational representative.

For $R$ regular at the origin in $d+1$ variables put
\[
 \diag R(z)=\sum_{n\ge0}[X_0^n\cdots X_d^n]R\,z^n.
\]
We use $\dg(f)$ for the least $d$ in such an expression with $R$ rational over $\Q$. Harder and Kramer-Miller \cite[Lemma 3.2 and Remark 4.2]{hkm} relate these two grades and discuss a conditional separation of the corresponding classes. Jordan's preprint \cite[Corollary B]{jordan} gives $\dg(H)=\dg(S)=2$. Its Corollary E separates the two constructions for $S$ assuming Rohrlich--Lang. The distinction between existence and a formula matters here. We prove the obstruction unconditionally and give the rational function for $S$ explicitly.

\begin{mainthm}\label{mainA}
Both $\hg(H)$ and $\hg(S)$ are infinite.
\end{mainthm}
\begin{mainthm}\label{mainF}
The rational function $\mathcal R$ of \eqref{e19}, defined over $\Q$ by a $42\times42$ Sylvester determinant and a finite average, is regular at the origin and satisfies $\diag\mathcal R=S$. No rational function in fewer variables has diagonal $S$.
\end{mainthm}

\subsection{Why two colours suffice}
A putative product may have many factors. After passage to progressions, however, an algebraic factor with uncancelled parameters must use the integer class exactly once as a lower parameter. Both series offer only two copies. These force two rows of alternating signs on a circle. The rows need not be visible in the displayed parameters. A positive jump in one may cancel a negative jump in the other. Even without such pairs, an assignment on one block of a progression need not repeat on the next. Sections \ref{s1}--\ref{colouring} treat these difficulties in turn.

\subsection{Why a contour still works}
The usual coefficientwise product of two algebraic series can be written as a contour integral. Theorem~\ref{mainA} rules out that interpretation here. Instead, the two arguments in Section~\ref{curve} approach a common branch point. Each branch changes sign on the contour, while their product returns to its initial value. The local analytic factor left by removing the square roots yields the simple root needed for diagonal extraction.

\section{Signed data on the circle}\label{s1}
We ignore finitely many coefficients when taking ratios. Changing finitely many coefficients preserves algebraicity. In a product we can prescribe all factors at the exceptional indices, setting all but one to $1$. Taking coefficients in one residue class preserves algebraicity by averaging $F(\zeta z)$ against powers of roots of unity, dividing by a monomial, and substituting $z^{1/m}$. Conversely we can interleave algebraic series by $\sum_{r=0}^{m-1}z^rF_r(z^m)$.

Write the ratio of the eventually nonzero sequence $c_n$ as
\[
 \frac{c_{n+1}}{c_n}=\lambda\prod_a(n+a)^{e(a)},\qquad
 \lambda\ne0,\quad e(a)\in\Z
 \tag{1}\label{e1}
\]
where $e$ has finite support and the input $a$ are rational. Auxiliary factors may initially have complex parameters. Algebraic series with such a ratio have $\sum e=0$. Indeed an excess on top gives radius zero, and an excess below gives an entire algebraic function, hence a polynomial by the polynomial growth bound from its equation. A product of finitely many algebraic series coefficientwise has exponentially bounded coefficients. On common progressions the reciprocal theorem below allows the same balance test to be applied factor by factor.

\step{Signed data.} On $\T=\Q/\Z$ set $v(x)=\sum_{a\equiv x} e(a)$ and $h=-v(0)$. Representatives of points on the circle are in $[0,1)$. A nonzero function $w$ of finite support is admissible if $w(0)=-1$ and after multiplying positions by any unit modulo a common denominator, the nonzero signs in order from $0$ alternate cyclically
\[
 -1,\ +1,\ -1,\ +1,\ \ldots,\ -1,\ +1 .
\]
One can enlarge the common denominator freely. Every unit modulo a divisor lifts to a unit modulo the larger modulus by the Chinese remainder theorem.

\begin{proposition}[Necessary condition]\label{necessary}
Suppose the parameters in \eqref{e1} belong to $(0,1]$, $\sum e=0$ and $v\ne0$. If the series has finite grade, then $h>0$ and for some integer $m\ge1$ there exist admissible functions with
\[
 v(mx)=w_1(x)+\cdots+w_h(x)\qquad (x\in\T).\tag{2}\label{e2}
\]
The necessity of this identity holds for arbitrary integer shifts of the parameters.
\end{proposition}
The pullback $x\mapsto mx$ puts a copy of the original data in each of $m$ intervals. At every endpoint $j/m$ the sum is $-h$. Since a row can drop by at most one, every row must drop there. This is the feature that lets us compare different orderings even when $m$ is unknown.

\section{From algebraic factors to alternating signs}\label{s4.1}
Call a sequence recurrent if its shifts span a finite-dimensional space over $K=\C(n)$, modulo eventual equality. Equivalently it satisfies a nontrivial polynomial recurrence. Coefficients of algebraic series are recurrent by differentiation and coefficient extraction. Recurrent sequences are closed under products, by multiplying bases.

\subsection{The reciprocal theorem} By van der Put and Singer \cite{vps}, in the formulation of Petkov\v{s}ek and Zakraj\v{s}ek \cite{pz}, if an eventually nonzero sequence and its reciprocal are recurrent, then on each residue class of some common step it has rational successive ratio. In a factorization $\prod_i y_i=c$ satisfying \eqref{e1}, each factor is eventually nonzero and
\[
             1/y_i=(1/c)\prod_{j\ne i}y_j .
\]
Here $1/c$ has rational ratio and hence is recurrent. This is where the rational ratio of the target is used. We have no such hypothesis on an individual factor. The displayed identity gives a recurrence for its reciprocal without requiring that its reciprocal have an algebraic generating function.

Take the least common multiple of the resulting steps. Refinement preserves rational ratios by multiplication. Algebraicity of the sections follows from the root-of-unity filter in \S\ref{s1}.

\subsection{The interlacing theorem} Remove the geometric multiplier. For a balanced sequence with rational ratio, choose representatives of complex parameters modulo integers with real part in $(0,1]$. Moving a parameter by one changes the coefficients by a rational multiplier. After cancellations and a scalar normalization the tail is
\[
 R(n)b_n,\qquad b_n=\frac{\prod_{a\in U}(a)_n}{\prod_{b\in V}(b)_n},\qquad R\in\C(n)^\times .
\]
The multisets $U,V$ are disjoint modulo $\Z$ and have the same size $s$. If $s=0$ the signed data vanish. Suppose $s>0$. Put $P(t)=\prod_U(t+a)$, $Q(t)=\prod_V(t+b)$, $\theta=z\,d/dz$ and $b(z)=\sum b_nz^n$. The recurrence gives
\[
          \mathcal L b=Q(-1),\qquad
          \mathcal L=Q(\theta-1)-zP(\theta).
\]
\noindent For $s>0$, the homogeneous solution space $W$ of $\mathcal L$ is irreducible and regular singular. Its monodromy at $1$ is a nonidentity reflection, possibly unipotent. These are the Levelt and Beukers--Heckman results \cite[\S3]{bh}. By \cite[Theorem 4.8]{bh}, for rational parameters finite monodromy is equivalent to strict interlacing in every unit ordering. The converse direction from finite monodromy also forces rational parameters, since both local spectra then consist of roots of unity. In rank one the same statements follow from the first-order equation.

\begin{lemma}[Reduction to interlacing]\label{red}
If the coefficients $R(n)b_n$ give an algebraic series and $s>0$, the reduced parameters are rational and the signed data are admissible. Conversely, an admissible row gives an algebraic series with coefficients $b_n$.
\end{lemma}
\begin{proof} The issue is the multiplier $R$. Moving parameters by integers changes $R$ without changing the local spectra. We first remove this multiplier from the monodromy calculation. If the series of $R(n)b_n$ is algebraic, clearing the denominator of $R$ makes $T(\theta)b$ algebraic for some nonzero polynomial $T$. The kernel of $T(\theta)$ on $W$ is invariant under continuation because its coefficients are single-valued. The map is injective on $W$. Otherwise it kills $W$ by irreducibility, making all its solutions exponential polynomials in $\log z$ with trivial monodromy at $1$. Branch differences of $b$ lie in $W$ because the right side $Q(-1)$ is single-valued. Two continuations with the same image under $T(\theta)$ must therefore coincide. The image has finitely many branches, so the same is true of $b$. Adjoining the constant component to the companion system preserves regular singularities (the extra entry is $Q(-1)/(z(1-z))$). Thus the branches have moderate growth and $b$ is algebraic. This step handles complex parameters and arbitrary shifts before applying interlacing. Compare \cite{fy}.

\step{Recovering the homogeneous equation.} For $s>0$ the reduced $b$ cannot be rational. Otherwise its coefficients on a tail would be $\sum_i p_i(n)\lambda_i^n$ for distinct nonzero $\lambda_i$, by partial fractions. Such exponentials are independent over $\C(n)$, as seen by clearing denominators and applying powers of the shifts $\sigma-\lambda_i$ to kill all but one term. The recurrence would give $P(n)/Q(n)=\lambda_i p_i(n+1)/p_i(n)$, whose signed data are zero. Since a single-valued algebraic function is rational, at least one branch difference is nonzero. Consequently the branch differences span $W$ by irreducibility, and monodromy on $W$ is finite because it permutes a finite spanning set. The last point is to locate the integer parameter. We must have $1\in V$, for otherwise $Q(-1)\ne0$, and the average of the branches is a rational solution of $\mathcal L y=Q(-1)$. Its Laurent series cannot start at a negative integer $j$, since $Q(j-1)\ne0$. The recurrence at zero then forces $y=b$, impossible.

Thus interlacing gives the precise signed condition
\[
 \text{nonempty reduced data of an algebraic factor are admissible.}
\]
Conversely, with admissible data we have $1\in V$, so $b$ solves the homogeneous equation. Finite monodromy and regular singularities make $b$ algebraic. This is the converse for the reduced Pochhammer quotient.\end{proof}

\begin{proof}[Proof of Proposition~\ref{necessary}]
By \S\ref{s4.1}, coefficients of any putative algebraic factors are hypergeometric on common progressions, meaning their successive ratios are rational functions of the progression index. Restrict first to indices $mn$. The choice of this residue keeps the integer class at zero. In the ratio $c_{m(n+1)}/c_{mn}$ the terms attached to one parameter are obtained from
\[
  \prod_{j=0}^{m-1}(mn+a+j)
   =m^m\prod_{j=0}^{m-1}\left(n+\frac{a+j}{m}\right).
\]
The constant affects only the geometric multiplier. Each $a$ in \eqref{e1} produces $(a+j)/m$, $0\le j<m$, with the same signed multiplicity. Thus the new signed data are $v(mx)$. By \S\ref{s4.1} every factor contributes zero data or an admissible function. This also proves balance by adding degrees. Counting at $0$ gives exactly $h$ nonzero contributions.
\end{proof}

\section{The obstruction on every progression}\label{colouring}

\subsection{Eliminating hidden cancellations}\label{s2.1}

\begin{proof}[Proof of Theorem~\ref{mainA}]
First we locate every possible cancelling pair by considering its image in a single block. We then compare the colours of the surviving jumps, keeping the carry from one block to the next.
For $H$ the numerator positions are $1,4,5$ in ninths, with a single minus at $3$ and a double minus at $0$. For $S$ the corresponding numbers in fourteenths are $2,4,8$ and $7,0$. Thus $h=2$ in both cases. At each $j/m$ in \eqref{e2} both signs are negative. Inside each of the $m$ open intervals between these points, each factor therefore starts and ends with a plus and has running sum $0$ or $1$. Each visible simple jump belongs to exactly one factor since two numbers in $\{-1,0,1\}$ summing to $\pm1$ include a zero. At an invisible position the two jumps sum to zero. A nonzero cancellation must have one upward jump and one downward jump. Just before it the two running sums must therefore be $0$ and $1$ in some order. The cancellation exchanges their values. In particular the total must be $1$ there in \emph{every} ordering by units. This condition depends only on the given parameters.

\step{No invisible positions.} Project any such point $x$ to $y=mx\bmod1$. After multiplication by each unit $k$, the point $\{ky\}$ must lie where the running sum of the reordered base data is $1$. For $k=1$ these open sets are
\[
 H:\ (1/9,3/9)\cup(4/9,5/9),\qquad
 S:\ (2/14,4/14)\cup(7/14,8/14).
\]
Each fits in an arc shorter than half a turn. This length restriction rules out most denominators at once. We give the orbit argument since the cancellation could occur far outside the visible grid. Write $N=9,14$ respectively. Write $y=A/q$ in lowest terms. Take all $k\equiv1\bmod N$ coprime to $q$. Every such class modulo $\lcm(N,q)$ lifts to a unit modulo a common denominator of all the rows and $mN$. Thus the argument is independent of the other hidden positions. If any prime of $N$ occurs to a higher power in that denominator, the orbit contains a translate of a full equally spaced set of at least two points, by varying just the highest digit at that prime. More explicitly, if $p^a\Vert q$, $p\mid N$ and $p^a\nmid N$, take $k=1+jq/p$ modulo $q$ for $0\le j<p$. These residues are units and agree with one modulo $\gcd(N,q)$, so they are compatible with the constraint modulo $N$. Their images of $y$ differ by $A/p$ on the circle. Such a set has gaps of length at most $1/2$, which is impossible. Write $q=q_0d$ with $q_0\mid N$ and $(d,N)=1$. The Chinese remainder theorem separates $y$ into the sum of points of orders $q_0$ and $d$. The first is fixed and the second runs over all primitive $d$-th roots. Only $d=1,2,3,6$ can fit. Indeed $4\mid d$ gives antipodes, and for odd $d\ge5$ the residues $\pm1,\pm(d-1)/2$ leave no gap of half a turn. For twice an odd number the set is a half-turn translate of the odd case.

For ninths, $3\nmid d$, and for fourteenths, $2\nmid d$. Thus $y$ has denominator dividing $18$ or $42$, respectively. The following complete check lists numerators left in the open sets and a unit that excludes each. Here $k$ multiplies both $y$ and the signed positions.
\[
\begin{array}{ccll}
\toprule
 &\text{denominator}&\text{numerators}&\text{excluding unit}\\
\midrule
H&18&3,4&5\\
 &18&5,9&7\\
S&42&7,8,9,10,11,22,23&11\\
\bottomrule
\end{array}
\]

\step{Colour the visible jumps.} Denote the factor owning $(a/N+j)/m$ by $C_a(j)$, with $j$ modulo $m$. In a block of type $+-++$ the first plus and the minus must have equal colours, and the last two pluses differ. For $++-+$ the last plus matches the minus and the first two differ. To read a reordered block using the \emph{inverse} unit $d$, its entry at offset $a/N$ has original colour
\[
              C_{da\bmod N}\big(dj+\lfloor da/N\rfloor\big).                 \tag{3}\label{e3}
\]
Indeed inverse multiplication simply relabels the points.

For $H$, order one gives $C_4(j)\ne C_5(j)$. The two comparisons with the minus are
\[
\begin{array}{ccl}
\toprule
 d &\text{ordered offsets}&\text{forced equality}\\\midrule
 4+9t & 1,3,7,8 & C_4(j)=C_3(j+1+2t),\\
 7+9t & 2,3,4,7 & C_5(j)=C_3(j+1+t).\\\bottomrule
\end{array}
\]
For example, when $d=4+9t$, the preimages of offsets $1$ and $3$ have numerators $4$ and $3$. Even though the reordered jumps are in one block, their preimages can be in different blocks. Each assertion is used only for $d$ prime to $9m$. Indeed the first comparison in \eqref{e3} uses offsets $1,3$, with carries $t,1+3t$. The second uses $2,3$, with carries $1+2t,2+3t$. Subtract the first carry in each comparison and reindex by the bijection of block indices.
\subsection{Why no longer progression helps}\label{s2.2}
The two comparisons would contradict order one immediately if they involved the same block. It suffices to make the two arguments of $C_3$ agree modulo a period of that function. Varying the second inverse unit supplies such a period.

Choose an even $t$ so that both $7+9t$ and $7+9(t+2)$ are prime to $9m$. The Chinese remainder theorem applies. At $2$ both numbers are odd, at $3$ there is no restriction, and at larger primes at most two residues are forbidden. The second matching identity gives $C_3(j+1+t)=C_3(j+3+t)$, so $C_3$ has period $2$. For the first formula choose any $t$ with $4+9t$ a unit. Its offset $1+2t$ is odd, as is the offset $1+t$ in the second formula for the even choice above. Hence $C_4(j)=C_5(j)$, a contradiction.

\step{The sevenths.} For $S$, the first order gives $C_8=C_7$ and $C_2\ne C_4$ pointwise. Using $d=1+14t$ in \eqref{e3} gives $C_8(j)=C_7(j-t)$. Choose both $t$ and $1+14t$ prime to $m$ by avoiding at most two residues at odd primes and taking $t$ odd. Combining the two formulas gives invariance of $C_7$ under translation by $t$, which generates $\Z/m\Z$. Thus $C_7$ is constant. Multiplying positions by $3$ and $5$ modulo $14$ (lifting to units modulo $14m$) pairs respectively the original $2$ and $4$ with the original $7$. The ordered offsets in these comparisons are $6,7,10,12$ in both cases. In each case the pattern is $+-++$, so the first plus matches the minus. The block index in each pulled-back first plus runs through all residues because the inverse multiplier is a unit. The carry in the minus index has no effect on a constant colour. Both original colours are the same constant, another contradiction. This proves Theorem~\ref{mainA} using the inputs in \S\ref{s4.1}.\end{proof}

\subsection{What a single block records}
Figure~\ref{fig:circle} shows the contradiction for $H$ when $m=1$. The inverse multiplier in \eqref{e3} is essential for longer progressions, since it identifies which copy of an original jump has moved to the displayed position.
\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=.087\linewidth,y=1cm,font=\small]
\foreach \h/\d in {2.6/1,1.3/4,0/7}{
 \draw[black!50] (0,\h)--(9,\h);
 \node[left] at (-.16,\h) {$k=\d$};
 \foreach \a in {0,9}{\fill (\a,\h) circle(1.8pt);}
 \draw[fill=white,thick] (3,\h) circle(3pt) node[above=3pt] {$-3$};
}
\foreach \x/\h/\a in {1/2.6/1,4/2.6/4,5/2.6/5,2/1.3/5,4/1.3/1,7/1.3/4,1/0/4,7/0/1,8/0/5}{
 \fill[teal!75!black] (\x,\h) circle(3pt) node[above=3pt,black] {$+\a$};}
\foreach \a/\b/\h in {2/3/1.3,1/3/0}{
 \draw[teal!75!black,thick] (\a,\h-.13)--++(0,-.12)-|(\b,\h-.13);
 \node[below,font=\footnotesize] at ({(\a+\b)/2},\h-.25){same};}
\draw[thick,dashed] (4,2.47)--(4,2.35)-|(5,2.47);
\node[below,font=\footnotesize] at (4.5,2.35){different};
\end{tikzpicture}
\caption{Three orders of the ninths. Positions are multiplied by $k$ modulo nine, but the labels keep the original numerators. The two lower rows pair $5$ and $4$ with the same minus. The top row requires them to have different colours.}\label{fig:circle}
\end{figure}
\step{Positive control.} Replace $5/9$ in $H$ by $7/9$. Here an invisible pair at $2/3$ is possible. One factor has upper parameters $1/9,4/9,7/9$ and lowers $1/3,2/3,1$. The second has upper $2/3$ and lower $1$. After every unit multiplication the first three upper points occupy one open third each. Both factors are algebraic, and the grade is two. This known example \cite[Proposition D]{jordan} explains why checking only partitions of the displayed parameters could give a false negative.

For every $m$, pull back the two rows along $x\mapsto mx$. The hidden pair occurs at \emph{all} $(j+2/3)/m$. Under a unit the pullback repeats the corresponding conjugate block. This is a witness even at $m=3$. Searching only visible jumps removes precisely this witness.
\step{An independent finite check.} A separate two-row search enforces the sum at every position and runs the path test on both rows together. It permits cancellations at \emph{every} unused point. On grids of sizes $18m,42m,18m$ for $H,S$ and the control, respectively, at $1\le m\le6$, only the control passes, at every step. On the visible points alone it passes just at $2,4,6$. The proof in \S\ref{s2.1}--\S\ref{s2.2} uses no search.
The script \texttt{circle-controls.py} in the supplement implements this check.

\section{A rational diagonal for the sevenths series}\label{curve}

\subsection{A collision of branch points}\label{s10.1}
Jordan \cite[Corollary B and (1.5)]{jordan} gives an existence theorem and describes a genus-three family near infinity. The explicit rational function is a separate question. Combining Theorem~\ref{mainA} with \eqref{e19} also removes the Rohrlich--Lang hypothesis in \cite[Corollary E]{jordan}. Our curve is defined at the point needed for diagonal extraction. The key is to put the cusp at a collision of two branch points. This permits an integral of two algebraic functions even when an ordinary Hadamard factorization is impossible.

\step{A general identity.} Take three upper parameters $\alpha_i$ of sum one. Write $A(T)=\prod_i(T+\alpha_i)$, $A^-(T)=\prod_i(T-\alpha_i)$ and
$C(T)=\prod_{c\in\Gamma}(T+c)$ for $\Gamma=(b,1/2,1-b)$. Suppose the equation
\[
             C(D_s-1)F=sA(D_s)F,\qquad D_s=s\,d/ds                   \tag{13}\label{e13}
\]
has a solution $F(1+x)=x^{-1/2} f(x)$ with $f$ holomorphic and $f(0)=1$. Define
\[
 I(z)=\frac{1}{2\pi i}\oint_{|s-1|=\epsilon}F(s)F(s/z)\,\frac{ds}{s}
\]
on a small positive circle and for $|z-1|$ sufficiently small. Choose the product of the square roots to agree with the square at $z=1$. Each factor changes sign around the circle. Their product is single-valued there and depends holomorphically on $z$. The residue at $z=1$ gives $I(1)=1$.

The local character of the integral is important. For fixed $z$ the singularities in the $s$-disc occur at $1$ and at $z$. As $z$ tends to $1$, the contour may stay fixed. What changes is the region inside it. Figure~\ref{collision} records the two signs that make this possible.

\begin{figure}[htbp]\centering
\begin{tikzpicture}[font=\small,scale=.93]
\foreach \p in {0,6}{
\draw[thick,teal!80!black] (\p,0) circle (1.43);
\draw[teal!80!black,thick,->] (\p+1.43,0) arc(0:58:1.43);
}
\draw[dotted] (-1.7,0)--(1.7,0);
\fill (0,0) circle(1.9pt) node[below] {$1$};
\fill (.83,0) circle(1.9pt) node[below] {$z$};
\draw[densely dashed] (.415,0) ellipse (1 and .56);
\node at (.38,.84) {$(-1)(-1)$};
\draw[->] (1.96,0)--(4.03,0) node[midway,above] {$z\to1$};
\draw[dotted] (4.3,0)--(7.7,0);
\fill (6,0) circle(2pt) node[below] {$1$};
\node at (6,.57) {simple pole};
\end{tikzpicture}
\caption{The fixed contour in the $s$-plane. Each square root changes sign around the outer circle. At collision their product contributes a simple pole, and the normalization $f(0)=1$ fixes its residue. The dashed oval surrounds the same two points.}\label{collision}
\end{figure}

\begin{proposition}[Contour identity] Under these hypotheses,
\[
 I(z)={}_3F_2\left(\alpha_1,\alpha_2,\alpha_3;1/2,1;
                    -\frac{(z-1)^2}{4z}\right).                     \tag{14}\label{e14}
\]
\end{proposition}
When $f$ is algebraic this will give an algebraic bivariate diagonal by a local change of coordinates. For the particular parameters of $S$ we specify $f$ by an explicit polynomial with a simple root. This lets us perform the conversion to a rational function directly.

\step{How to find the auxiliary equation.} The transformed equation in \S\ref{s10.2} pairs the spectra $\alpha$ and $-\alpha$. For sevenths, the three numbers $1/4,1/2,3/4$ separate the residues $1/7,2/7,4/7$ cyclically in all unit orderings. This suggests an algebraic intermediate equation by \cite{bh}. The polynomial certificate below verifies the needed branch directly.

\subsection{A telescoping certificate for the period}\label{s10.2}
\begin{proof}
We first eliminate the auxiliary polynomial $C$ under the integral. The involution $z\mapsto 1/z$ will then identify the resulting solution at the collision. Write $G(t)=F(1/t)$. Since $1-\Gamma=\Gamma$ as multisets, equation \eqref{e13} gives
\[
                        A^-(D_t)G=t C(D_t)G .
\]
Set $t=z/s$ in the integrand. Then $D_z$ acts on $G(t)$ as $D_t$. The contour is fixed, so differentiating under the integral sign and integrating by parts yields
\[
\begin{aligned}
  A^-(D_z)I(z)
     &=\frac z{2\pi i}\oint (s^{-1}F(s))\,C(D_t)G(t)\,\frac{ds}{s}\\
     &=\frac z{2\pi i}\oint C(D_s)(s^{-1}F(s))\,G(t)\,\frac{ds}{s}\\
     &=z A(D_z)I(z).
\end{aligned}
\]
The sign in the middle line comes from two sources. Acting on $G(z/s)$, the Euler derivative in $s$ is the negative of the Euler derivative in $t$. Moving this derivative to the first factor by integration by parts cancels that sign. The boundary term is zero because the two branches change sign together.

The last line uses $C(D_s)(s^{-1}F)=s^{-1}C(D_s-1)F$ and a second integration by parts.

\step{The total derivative.} For a polynomial $P$ let
$\Delta_P(L,R)=(P(L)-P(R))/(L-R)$. On a product $U(s)V(t)$ let $L,R$ differentiate the respective factors by their Euler operators, before setting $t=z/s$. Along the contour $L-R$ becomes $s\,d/ds$ at fixed $z$. Thus the integrand of $(A^-(D_z)-z A(D_z))I$ before the measure $ds/s$ is the total Euler derivative of
\[
 z\left[\Delta_A(L,R)\big(F(s)G(t)\big)
       -\Delta_C(L,R)\big(s^{-1}F(s)G(t)\big)\right]_{t=z/s}.
\]
All terms return to the same branch after one circuit. This gives an explicit creative-telescoping certificate without a choice of homology basis.

\step{Identifying the solution.} The substitution $s\mapsto s/z$ and deformation of the contour show $I(z)=I(1/z)$. Both circles surround the two colliding points, and the signs agree by continuation from $z=1$. In the coordinate $w=(z-1)/(z+1)$ this symmetry sends $w$ to $-w$. Hence $I(z)$ is holomorphic as a function of $X=-w^2/(1-w^2)$ near zero.

For $\theta=X\,d/dX$ one has $\theta=wD_z$ on pullbacks, and $D_z w=(1-w^2)/2$. The coefficients in the pullback can be checked independently of the parameters. Put $D=D_z$, $b_0=(1-w^2)/2$ and write $A(T)=T^3+T^2+e_2T+e_3$. Then
\[
 (wD)^2=w^2D^2+wb_0D,\qquad
 (wD)^3=w^3D^3+3w^2b_0D^2+w b_0(b_0-w^2)D .
\]
Collecting powers of $D$ gives the coefficient vector $X(-w,-1,-we_2,-e_3)$ in descending order. Since $(1-z)/(1+z)=-w$, this gives the identity on pullbacks
\[
 \theta^2(\theta-1/2)-X A(\theta)
            =\frac{X}{1+z}\big(A^-(D_z)-z A(D_z)\big).
\]
The unique holomorphic solution of the left equation with value one at zero is the series in \eqref{e14}, by coefficient comparison. This proves the identity.\end{proof}

\subsection{The polynomial defining the curve}\label{s10.3}
For the remainder of this section let $\alpha=(1,2,4)/7$ and $\Gamma=(1,2,3)/4$. Use the following integer polynomial. Each row gives $i$, the starting exponent $j_0$ and a list of consecutive coefficients in increasing order of $j$. Missing coefficients, including the whole row $i=20$, are zero.
\[
                  P(s,Y)=\sum_i Y^i s^{j_0(i)}
                                  \sum_{\ell\ge0} c_{i,\ell}s^\ell .
\]
\begin{center}
\setlength{\tabcolsep}{7pt}\renewcommand{\arraystretch}{1.07}\small
\begin{tabular}{rrl}
\toprule
$i$&$j_0$&$c_{i,0},c_{i,1},\ldots$\\
\midrule
21&0&$-884272562962432$\\
19&1&$773738492592128$\\
18&2&$497403316666368$\\
17&2&$-217613951041536$\\
16&3&$-217613951041536$\\
15&3&$21218593865728,\ -27263425839104$\\
14&4&$43115689279488,\ 12583119618048$\\
13&4&$13492928512,\ 6692492541952$\\
12&5&$-2933748170752,\ -4055588798464$\\
11&5&$-184116516864,\ -1929901826048,\ 74899521536$\\
10&6&$105413504000,\ 856800960512$\\
9&6&$-24248025536,\ 183440395264,\ -31905563648$\\
8&7&$44711767744,\ -92691354112,\ -4041977856$\\
7&7&$-1045030448,\ -27450421712,\ 11151396480,\ -49172480$\\
6&8&$440554688,\ 7988684032,\ -312398912$\\
5&8&$-25243428,\ 24396904,\ -1106258692,\ 263424$\\
4&9&$11032252,\ -36333304,\ 77217532,\ 790272$\\
3&9&$-68257,\ -1668009,\ 5423173,\ -3686907$\\
2&10&$686,\ 122794,\ -247646,\ 124166$\\
1&10&$-49,\ 1911,\ -5439,\ 5341,\ -1764$\\
0&11&$8,\ -32,\ 48,\ -32,\ 8$\\
\bottomrule
\end{tabular}
\end{center}

At $s=1$ the polynomial factors as
\[
 P(1,Y)=-52706752\,Y^4(Y-1)(4Y-1)^8(4Y^2+3Y+1)^4.
\]
Thus $Y=1$ is simple and all the other roots have modulus strictly less than one. Define $f(0)=1$ by $P(1+x,f(x)^2)=0$. The Taylor coefficients are rational, beginning $1,17/56,-4451/43904$.

\step{The family and differential.} For $z$ near one take the normalization of the curve
\[
 P(s,(s-1)U^2)=0,\qquad
 P(s/z,(s/z-1)V^2)=0,\qquad \omega_z=UV\,ds/s .
\]
Use the sheets specified by the two local branches in \S\ref{s10.1}. A single circuit closes on the quotient by $(U,V)\mapsto(-U,-V)$, where the form descends. Equivalently use two circuits upstairs and divide the period by two. This explicit family does not require a genus-three model.

\subsection{Verifying the algebraic branch}\label{s10.4}
Put $Y=(s-1)F^2$ with $F(1+x)=x^{-1/2}f(x)$. The following certificate checks \eqref{e13} by polynomial arithmetic in $\Z[s,Y]$. Define
\[
 \begin{aligned}
 B&=2(s-1)YP_Y,\qquad U=-s\big((s-1)P_s+YP_Y\big),\\
 \mathcal D&=2s(s-1)Y(P_Y\partial_s-P_s\partial_Y).
 \end{aligned}
\]
Implicit differentiation gives $D_s F/F=U/B$ and $\mathcal D=B D_s$ along the branch. The denominators are nonzero on a sufficiently small punctured disc by simplicity at $s=1$.

For a list of three pairs $(a,b)$ start with $N_0=1$ and apply successively
\[
             N_{j+1}=B(aU+bB)N_j+aB\mathcal D N_j-2jaN_j\mathcal D B .
\]
After $j$ steps the result of applying the first $j$ operators $aD_s+b$ to $F$ is $FN_j/B^{2j}$ by the product rule. Write $N_-$ for the last numerator with pairs $(4,-1),(4,-2),(4,-3)$ and $N_+$ for the one with $(7,1),(7,2),(7,4)$. The check is
\begin{equation}
                \operatorname{rem}_Y\big(343N_--64sN_+,P\big)=0 .
                \tag{15}\label{e15}
\end{equation}
Indeed the two products after division by $4^3,7^3$ give $C(D_s-1)$ and $A(D_s)$.

\step{Exact arithmetic.} The program \textsf{septic\_certificate.py} expands the numerator in \eqref{e15}. It has 2,527 nonzero monomials. In descending $Y$-degree $j\ge21$, divide that coefficient by $-884272562962432$ and subtract the resulting polynomial times $Y^{j-21}P$. Each division is exact in $\Z[s]$. The quotient has 1,865 monomials. The program multiplies back and verifies the differential identities of Section~\ref{s10.2}. Thus \eqref{e14} holds for the specified branch.

\step{Recovering the table.} One can expand the exponent $-1/2$ solution of \eqref{e13} at one and seek a relation for $Y$ in the span of $s^jY^{21-i}$ with $0\le i\le21$ and $\lceil i/2\rceil\le j\le\lfloor5i/7\rfloor$. These bounds reflect the exponents at zero and infinity. Only the exact division is needed for the proof.

\subsection{From the contour to a resultant}\label{s10.5}
The next change of variables keeps every denominator invertible at the origin. Let
\[
\begin{gathered} z=\frac{1+w}{1-w},\qquad s=1+u,\qquad v=w/u,\\
 d=\frac{1+uv}{1-uv-2v},\qquad s'=(1+u)\frac{1-uv}{1+uv}.\end{gathered}
\]
The square-root part of the integrand is
\[
       \frac{1}{\sqrt{(s-1)(s/z-1)}}=\frac1u\sqrt{d}.
\]
Use the square root with value one at $u=v=0$. Put
\[
             G(u,v)=\sqrt d\, f(u) f(s'-1).
\]
The roles of $u$ and $v$ differ at this stage. First expand $G(u,v)/(1+u)$ as a power series in two independent variables. On a fixed small circle in $u$, take $|w|$ small enough that $v=w/u$ stays inside its disc of convergence. A monomial $u^iv^j$ becomes $u^{i-j}w^j$. Integration against $du/u$ keeps it exactly when $i=j$. By \eqref{e14},
\[
  \sum_{n\ge0}[u^nv^n]\frac{G(u,v)}{1+u}\,w^n
           = I\left(\frac{1+w}{1-w}\right)
           = S\left(\frac{w^2}{w^2-1}\right).                       \tag{16}\label{e16}
\]

\step{A single equation with a simple root.} Define the explicit rational-coefficient polynomial in $W$
\[
 \boxed{\displaystyle D(u,v,W)=\operatorname{Res}_{Y}\!
 \left(P(1+u,Y),\ (dY)^{21}P\left(s',\frac{W^2}{dY}\right)\right).} \tag{17}\label{e17}
\]
The second entry is interpreted after cancelling the displayed powers of $Y$. Both polynomials have degree at most 21 in $Y$, and the first has constant nonzero leading coefficient. The second can lose degree at specialization. Throughout we take the determinant with the same two degree bounds, including zero coefficients. Use the $42$ columns of their multiples by $1,Y,\ldots,Y^{20}$ in the basis $1,Y,\ldots,Y^{41}$. The determinant sign is immaterial.

Let $A_i,B_j$ run through the roots of $P(1+u,Y)$ and $P(s',Y)$ with multiplicities. Up to a nonzero constant, \eqref{e17} is
\[
                        \prod_{i,j}\big(W^2-d A_iB_j\big).
\]
Indeed, writing the common leading coefficient of $P$ as $a$, the second polynomial is $a\prod_j(W^2-dYB_j)$. Evaluation at all $A_i$ and multiplication by $a^{21}$ gives the determinant up to sign. This polynomial identity survives degree loss, including at $u=v=0$. Consequently $D(u,v,G(u,v))=0$. At $u=v=0$ all roots of $P(1,Y)$ other than $1$ have modulus less than one, and $1$ is simple. Only one pair can give $A_iB_j=1$. Thus $D_W(0,0,1)\ne0$.

It is important here to look at products of roots. Simplicity of $1$ for $P(1,Y)$ alone would not rule out another pair of roots whose product is $1$. The modulus inequality rules out all those pairs at once.

This last check avoids a possible ambiguity of elimination. The resultant has many branches, yet precisely one passes through the required point. Its local equation can therefore be used directly for rational diagonal extraction.

\subsection{The three-variable rational function}\label{s10.6}
In \eqref{e17} differentiate in $W$ before making any substitutions. Set
\[
 T(X,Y,Z)=\frac{Z(1+Z)}{1+XZ}\,
    \frac{D_W(XZ,YZ,1+Z)}{D(XZ,YZ,1+Z)} .                          \tag{18}\label{e18}
\]
Define a finite section by averaging over the indicated roots in an algebraic extension of the rational function field. Our answer is
\[
 \boxed{\begin{aligned}
 R_0(X,Y,Z)&=\frac1{16}
       \sum_{\substack{a^2=X,\ b^2=Y\\ c^4=Z}} T(a,b,c),\\
 \mathcal R(X,Y,Z)&= R_0\left(\frac{X}{XYZ-1},Y,Z\right).
 \end{aligned}}                                                    \tag{19}\label{e19}
\]
Equations \eqref{e17}--\eqref{e19} and the integers in \S\ref{s10.3} specify the rational function completely. The average is a field trace divided by 16. Equivalently multiply by the product of the conjugate denominators. Both the resulting numerator and denominator contain only powers of $a^2,b^2,c^4$ and have rational coefficients.

Denef and Lipshitz \cite{dl} give a general representation of an algebraic series in $k$ variables as a diagonal of a rational series in $2k$ variables. Here the simple root allows us to use just one auxiliary variable for the bivariate series. Only the coefficients on its diagonal have to survive.

\begin{proof}[Proof of Theorem~\ref{mainF}] The simple root selects one factor of the resultant. Its logarithmic derivative extracts the desired branch, as in the diagonal construction of Furstenberg~\cite{fur}. After substitution in \eqref{e18}, the denominator $D$ is divisible by $Z$. After this cancellation its constant term is $D_W(0,0,1)\ne0$. Thus $T$, its finite section and the final composition are regular at the origin.

In the local power series ring factor $D(u,v,W)=(W-G(u,v))E(u,v,W)$ with $E$ a unit near $(0,0,1)$. In the ring of power series in $u,v$ with Laurent series coefficients in $Z$, the constant term in $Z$ of
\[
          Z(1+Z)\frac{D_W(u,v,1+Z)}{D(u,v,1+Z)}
\]
is $G(u,v)$. Indeed the contribution of $E_W/E$ has strictly positive $Z$-order. For the other term expand $(1+Z)\sum_{j\ge0}(G-1)^j Z^{-j}$, whose constant term is $1+(G-1)$. There is no ambiguity in the order of expansion. Since $G-1$ has zero constant term, at bidegree $(i,j)$ its powers above $i+j$ do not contribute. The lowest possible power of $Z$ is therefore $-i-j$. Substitution $u=XZ,v=YZ$ leaves only nonnegative powers and gives the Taylor expansion of the regular quotient after cancelling $Z$. It converts the constant term at $u^i v^j$ to exponent $i+j$ in $Z$. Hence
\[
 [X^iY^jZ^{i+j}]T=[u^iv^j]G/(1+u).
\]
We have obtained a coefficient on the plane where the last exponent is the sum of the first two. We want the line on this plane where the first exponents agree, and only their even values occur in \eqref{e16}. This explains both the three indices in the section and the order of the last root of unity.

The root average takes exponents $(2n,2n,4n)$ to $(n,n,n)$. By \eqref{e16} the diagonal of $R_0$ is $S(t/(t-1))$. Indeed, writing $a_j=[u^jv^j](G/(1+u))$, the left side of \eqref{e16} is even, so $\sum_n a_{2n}t^n=S(t/(t-1))$. In the last substitution a monomial $X^iY^jZ^k$ acquires the factor $(XYZ-1)^{-i}$. This adds the same amount to all three exponents, so only $i=j=k$ contributes. Its contribution is $(t/(t-1))^i$. Thus the diagonal is composed with the same involution a second time. This proves $\diag\mathcal R=S$. Since a bivariate rational diagonal is algebraic \cite[Lemma 3.2]{hkm}, Theorem~\ref{mainA} proves optimality.\end{proof}

\step{Evaluation without radicals.} To evaluate the average using only rational operations, take the even part in $X$ of $T=P_0/Q_0$ by forming
\[
 \frac{P_0(X)Q_0(-X)+P_0(-X)Q_0(X)}{2Q_0(X)Q_0(-X)}
\]
with the other arguments fixed. Replace $X^{2j}$ by $X^j$ in numerator and denominator. Repeat once in $Y$ and twice in $Z$. This gives $R_0$ in \eqref{e19} by independent extraction of multiples of $2,2,4$. Use a unit denominator after the cancellation in \eqref{e18}.

\step{Independent determinant test.} Form the matrix of \eqref{e17} and clear its second polynomial by the unit $(1-uv-2v)^{21}(1+uv)^{14}$. At $u=v=0,W=1$ its leading $41\times41$ minor is invertible modulo $1009,1013,1019$. Over each field, normalize the last coordinate of a null vector to one and lift that vector and $W$ simultaneously by total degree modulo $(u^7,v^7)$. The augmented Jacobian is invertible. Without using the chosen branch or \eqref{e13}, both sections in \eqref{e19} and the final substitution give the reductions of
\[
           1+\frac{16}{343}X+\frac{2112}{117649}X^2
                               +\frac{405504}{40353607}X^3
\]
through degree three, by the constant-term calculation of Section~\ref{s10.6}.

\step{A check in the collision coordinate.} A separate test avoids both the Sylvester determinant and the differential equation. Write $q=z-1$, $u=s-1$, $f_i=[u^i]f(u)$ and $a_i=[u^i](f(u)/(1+u))$. On the fixed circle $|q|<|u|$, the second branch contributes $(1+q)^{1/2-\ell}(u-q)^{\ell-1/2}f_\ell$ in degree $\ell$ of its analytic factor. After including the first square root and the measure, taking the residue gives
\[
 I(1+q)=\sum_{j\ge0}(-q)^j
     \sum_{\ell=0}^{j} a_{j-\ell} f_\ell
        \binom{\ell-1/2}{j}(1+q)^{1/2-\ell}.
\]
Indeed the power of $u$ is $i+\ell-j-1$, so $i=j-\ell$. This also shows directly that every coefficient uses only finitely many terms. The program \texttt{residue-check.py} solves the simple-root equation one coefficient at a time over $\Q$ and checks this expansion against $S(-q^2/(4(1+q)))$ through degree 20. The proof for every coefficient is the contour identity.

\section{Consequences for the two grades}\label{consequences}

A diagonal of a bivariate rational function is algebraic \cite[Lemma 3.2]{hkm}. Thus Theorem~\ref{mainA} supplies the lower bound on the number of variables independently of the size of the resultant. Together the two theorems give
\[
                    (\dg(S),\hg(S))=(2,\infty).
\]
In particular, the conclusion of Jordan's Corollary E \cite{jordan} holds without Rohrlich--Lang. The obstruction applies even to factors over $\C$.
\begin{remark}
For $H$, Jordan \cite[Corollary B]{jordan} proves $\dg(H)=2$. Thus $H$ gives the same pair of grades. The argument with colours needs no choice of rational representative for either series.
\end{remark}

\section{Open problems}\label{open}

Can one exhibit a rational function in three variables with diagonal $H$? The equality of the two grade pairs does not produce a common construction. For $S$ the explicit polynomial selects an algebraic germ at the point of collision.

More generally, for which triples $\alpha_1+\alpha_2+\alpha_3=1$ does the construction of Section~\ref{curve} give a rational diagonal for $ {}_3F_2(\alpha_1,\alpha_2,\alpha_3;1/2,1;z)$? The contour identity uses the local exponent and the symmetry of the auxiliary lower parameters. Converting it to the displayed rational function also uses algebraicity and a simple root. These are conditions on the construction.

\bibliographystyle{plain}
\bibliography{references}
\end{document}